\documentclass[11pt,a4paper]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.35cm]{geometry}
\usepackage{amssymb,mathtools,alltt}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\hypersetup{pdftitle={The maximum diversity of intersecting families for n > 4k: a machine-checked proof of the Frankl-Wang conjecture in Lean 4},pdfauthor={Romain Kocupyr}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathcal{F}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\id}[1]{\texttt{#1}}

\title[Maximum diversity of intersecting families in Lean 4]{The maximum diversity of intersecting families for $n>4k$: a machine-checked proof of the Frankl--Wang conjecture in Lean 4}
\author{Romain Kocupyr}
\thanks{Independent researcher. ORCID: \href{https://orcid.org/0009-0004-3798-8232}{0009-0004-3798-8232}. Questions and corrections: GitHub Issues of the repository~\cite{repo}.}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
The diversity of a family $\F$ of sets is $\gamma(\F)=|\F|-\Delta(\F)$, where $\Delta(\F)$ is the largest number of members of $\F$ sharing a point. Frankl and Wang conjectured that every intersecting family $\F$ of $k$-subsets of an $n$-set with $n>4k$ satisfies $\gamma(\F)\le\binom{n-3}{k-2}$. They later proved this for $n>10k$, and Zhang proved it for $n\ge 4k$ when $n\ge 6000$. We describe a proof for all $k\ge2$ and all $n>4k$ that is checked in full by the Lean~4 kernel and assumes neither of these two theorems. The argument adapts Zhang's method of shadows. It reduces the conjecture to $k\ge4$ and $4k<n\le4k+4$, replaces his comparison of consecutive layers by a different quadratic-form estimate, and ends with two exact certificates: a rational one for $17\le n<100$, and a uniform one for all $n\ge100$ whose main parts are 84 positive polynomials and 310 Taylor-model boxes. Both are checked by the kernel, without \texttt{native\_decide}; the boxes and the finite rows for $n\ge18$ are evaluated there in integer arithmetic. The equality cases are not treated.
\end{abstract}

\maketitle

\section{Introduction}

Let $[n]=\{1,\dots,n\}$. A family $\F\subseteq\binom{[n]}{k}$ is \emph{intersecting} if any two of its members meet. Its \emph{diversity} is
\[
 \gamma(\F)=|\F|-\Delta(\F)=\min_{x\in[n]}|\{F\in\F: x\notin F\}|,
\]
where $\Delta(\F)$ is the maximum degree of a point. Katona asked how large the diversity of an intersecting family can be. For $n>4k$ the family
\[
 \mathcal T=\bigl\{F\in\tbinom{[n]}{k}: |F\cap\{1,2,3\}|\ge2\bigr\}
\]
has diversity exactly $\binom{n-3}{k-2}$. Lemons and Palmer~\cite{LP} proved that this value is optimal for $n\ge6k^3$. The range was then extended to $n>Ck$ for an absolute constant $C$ by Kupavskii~\cite{Kup}, to $n>72k$ by Frankl~\cite{Fr}, and to $n>36k$ by Frankl and Wang~\cite{FW36}. Frankl had conjectured that $n>3k$ suffices, which was disproved by Huang~\cite{Huang}, by Kupavskii~\cite{Kup} and by Wagner~\cite{Wagner}. Frankl and Wang~\cite{FW} conjectured that $n>4k$ is enough, and in 2026 they reached $n>10k$~\cite{FW10}. In December 2026 Zhang~\cite{Zhang} proved the bound for $n\ge4k$ when $n\ge6000$ and described the families attaining equality there. This left the cases $4k<n<6000$ with $n\le10k$. The full conjecture is stated as an open problem in the Formal Conjectures repository~\cite{FC}.

\begin{theorem}\label{thm:main}
Let $k\ge2$ and $n>4k$ be integers. Every intersecting family $\F\subseteq\binom{[n]}{k}$ satisfies
\[
 \gamma(\F)\le\binom{n-3}{k-2}.
\]
\end{theorem}

The statement checked by Lean uses the definition of diversity from~\cite{FC} without change:
\begin{quote}\small\begin{minipage}{\linewidth}
\begin{alltt}
def diversity \{n : \(\mathbb{N}\)\} (\(\mathcal{F}\) : Finset (Finset (Fin n))) : \(\mathbb{N}\) :=
  \(\mathcal{F}\).card - Finset.univ.sup fun x => (\(\mathcal{F}\).filter (x \(\in\) \(\cdot\))).card

theorem diversity_le_choose (n k : \(\mathbb{N}\)) (hk : 2 \(\le\) k) (hn : 4 * k < n)
    (\(\mathcal{F}\) : Finset (Finset (Fin n)))
    (h\(\mathcal{F}\) : (\(\mathcal{F}\) : Set (Finset (Fin n))).Intersecting)
    (hsize : \(\forall\) F \(\in\) \(\mathcal{F}\), F.card = k) :
    diversity \(\mathcal{F}\) \(\le\) (n - 3).choose (k - 2)
\end{alltt}
\end{minipage}\end{quote}
The subtractions are those of the natural numbers; since $k\ge2$ and $n>8$, none of them is truncated.

\subsection*{Scope} The proof is computer-assisted, and its numerical part is a component of the argument, not an illustration. It assumes neither Zhang's theorem for $n\ge6000$ nor the theorem for $n>10k$. It does use the ideas of~\cite{Zhang}: the passage to upper shadows, the choice of layers, the bound on exclusive sections (Claim~2.1 there), the long-range spectral estimate (Claim~2.2 there), the increments $u_i$ of Section~\ref{sec:slice} with the bound on their sum of squares, and explicit barrier functions with a correction for the starting density. We do not formalize Zhang's description of the equality cases, his endpoint $n=4k$, or his results on double-diversity. We make no claim of priority.

\section{Reduction to a chain of dense layers}

\begin{proposition}[\id{boundary\_reduction}]\label{prop:red}
Theorem~\ref{thm:main} is equivalent to its restriction to $k\ge4$, $4k<n\le4k+4$, and families such that no two points meet every member, that is, families of covering number at least $3$.
\end{proposition}

The ranks $k=2$ and $k=3$ are settled directly. If two points cover $\F$, the bound follows from the Kruskal--Katona theorem in Lov\'asz's form. For the restriction on $n$, let $\F_t$ be the family of all $t$-sets containing a member of $\F$. If $\gamma(\F)>\binom{n-3}{k-2}$, a strict form of Kruskal--Katona shows that, for $k\le t\le n-2$ and \emph{every} point $x$,
\begin{equation}\label{eq:strict}
 |\{G\in\F_t: x\notin G\}|>\binom{n-3}{t-2}.
\end{equation}
A counterexample of small rank therefore produces one of rank $\lfloor(n-1)/4\rfloor$ on the same ground set.

Fix a counterexample with $k\ge4$, so that $n\ge17$, and put $s=\lfloor n/4\rfloor$ and $h=\lfloor n/2\rfloor$. For $s\le t\le h$ let $b_t$ be the density of $\F_t$ in $\binom{[n]}{t}$, and let $d_t$ be the minimum over $x$ of the density of $\{G\in\F_t:x\notin G\}$ among the $t$-sets avoiding $x$. Each $\F_t$ is intersecting, so \eqref{eq:strict}, averaging over $x$, and the Erd\H{o}s--Ko--Rado theorem~\cite{EKR} give
\begin{equation}\label{eq:window}
 \frac{t(t-1)}{(n-1)(n-2)}<d_t\le b_t\le\frac tn .
\end{equation}
The families $\F_t$ are moreover nested and pairwise cross-intersecting. In Lean these properties, with monotonicity in $t$ and the conditional bound of Proposition~\ref{prop:excl}, form the structure \id{Chain}. The rest of the proof shows that no chain exists. The strategy is to push the lower bounds on $d_t$ and $b_t$ upward layer by layer until one of them violates an upper bound, in most cases $b_h\le h/n$.

\section{Exclusive sections}

\begin{proposition}[\id{Cross.exclusive}]\label{prop:excl}
Let $4\le t$ and $n\ge2t+1$, and put
\[
 T_t=\frac{(t-1)(t-2)(3n-2t-6)}{(n-2)(n-3)(n-4)},\qquad
 W_t=\frac{t(t-1)(t-2)(4n-3t-7)}{(n-1)(n-2)(n-3)(n-4)}.
\]
Let $\A\subseteq\binom{[n]}{t}$ be intersecting with $\gamma(\A)>\binom{n-3}{t-2}$ and $\gamma(\A)/\binom{n-1}{t}>W_t$. Then for any two points $x\ne y$, one of the families $\{A\setminus\{x\}: x\in A\in\A,\,y\notin A\}$ and $\{A\setminus\{y\}: y\in A\in\A,\,x\notin A\}$ has density at most $T_t$ among the $(t-1)$-subsets of $[n]\setminus\{x,y\}$.
\end{proposition}

This is a finite form of Zhang's Claim~2.1. It rests on two facts about cross-intersecting families, whose proofs start from the Kruskal--Katona theorem.

\begin{lemma}[\id{Cross.small\_deficit}]\label{lem:deficit}
Let $\A\subseteq\binom{[N]}{a}$ and $\B\subseteq\binom{[N]}{b}$ be cross-intersecting with $a\ge1$, $b\ge3$ and $a+b\le N$. If $\A$ omits at most $e\le\binom{N-3}{a}$ of the $a$-sets, then $\binom{N-3}{a}|\B|\le\binom{N-3}{b-3}\,e$.
\end{lemma}

\begin{lemma}[\id{Cross.common\_point}]\label{lem:common}
Let $\A,\B\subseteq\binom{[m]}{r}$ be cross-intersecting with $r\ge3$ and $m\ge2r$. If both have more than $\binom{m-1}{r-1}-\binom{m-4}{r-1}+\binom{m-4}{r-3}$ members, then some point is avoided by fewer than $\binom{m-4}{r-3}$ members of each.
\end{lemma}

Lemma~\ref{lem:deficit} is the parameter-three case, including $b=3$, of Lemma~2.1 in~\cite{Zhang}, which is attributed there to Frankl and Wang. Lemma~\ref{lem:common} is a special case of a theorem of Frankl and Kupavskii~\cite[Theorem~3]{FK}. The formal proof of the latter is direct. A count of shadows gives a dichotomy at each point: either both avoidance counts are small or both are large. If they were large at every point, a simultaneous shift of minimal width, applied to a pair that minimizes the number of members avoiding a fixed point, would lead to a contradiction. The shift acts on two auxiliary families and not on $\F$, so it need not preserve the point of maximum degree.

\section{Spectral estimates on the slice}\label{sec:slice}

Let $r\le w\le m/2$. Let $J$ average a function on $\binom{[m]}{r}$ over the $r$-subsets of a $w$-set, and let $K$ average it over the $r$-sets disjoint from a $w$-set. Write $(r)_i=r(r-1)\cdots(r-i+1)$ and
\[
 P_{r,i}=\frac{(r)_i}{(m-r)_i},\qquad \sigma_i=\sqrt{P_{r,i}/P_{w,i}} .
\]
On the harmonic component of degree $i\le r$, and in matching normalized coordinates, $J$ acts as $\sigma_i$ and $K$ as $(-1)^iP_{w,i}\sigma_i$. The slice is decomposed with the unnormalized up and down operators $U$ and $D$ of the Boolean lattice, which satisfy $DU-UD=(m-2r)I$ on rank $r$. No explicit basis is needed; one is given by Filmus~\cite{Filmus}.

\subsection*{Consecutive layers} Take $w=r+1$ and let $f,g$ be the indicators of nested, cross-intersecting layers with densities $a\le b$. Then $\langle Jf,g\rangle=a$ and $\langle Kf,g\rangle=0$. Set
\[
 \tau=\frac{\sigma_2-\sigma_3}{\sigma_2P_{w,2}+\sigma_3P_{w,3}},\qquad c=\sigma_3(1+\tau P_{w,3}).
\]
Then $J-\tau K$ has multiplier of absolute value at most $c$ on every degree $i\ge2$. (The finite certificate uses rational values of $\tau$, $c$ and $\rho$ for which this still holds.) Cauchy--Schwarz on these degrees leaves the degree-one part, a quadratic form in the vectors $(h_i)$ and $(h_i')$ of differences between the densities conditioned on containing and on avoiding the point $i$. Completing the square in this form gives, for every weight $\rho>0$,
\begin{equation}\label{eq:adj}
 a+(\tau-1)ab-\frac c2\Bigl(\rho\,a(1-a)+\frac{b(1-b)}{\rho}\Bigr)\le R\Bigl(\sum_{i}u_i^2-\frac{S^2}{m}\Bigr).
\end{equation}
Here $R$ is an explicit function of $r,m,\tau,c,\rho$, the number $u_i\ge0$ is the density of the upper layer conditioned on containing $i$ minus that of the lower layer conditioned on avoiding $i$, and $\sum_iu_i=S=m(b-a)$. The estimate is applied both to the sections avoiding a point, with $m=n-1$, and to the full layers, with $m=n$. In the first case Proposition~\ref{prop:excl} bounds each $u_i$ by some $u_{\max}$. In the second, such a bound follows from the lower bounds already obtained for $d_t$ and $d_{t+1}$ together with the assumption, made for contradiction, that $b_{t+1}$ does not exceed the proposed value. Then $\sum_iu_i^2$ is at most $S\,u_{\max}$, and at most $j\,u_{\max}^2+(S-j\,u_{\max})^2$ for a suitable integer $j\ge0$, for example $j=\lfloor S/u_{\max}\rfloor$. If $b$ were too close to $a$, inequality~\eqref{eq:adj} would fail, so $b$ must exceed a computable bound. This takes the place of the adjacent-layer estimate of~\cite{Zhang}, which is also spectral but has a different form.

\subsection*{Low starting density} For $n\ge60$, when $b_s$ is close to its lower limit in~\eqref{eq:window}, the certificate does not rely on consecutive steps alone. As in Zhang's Claim~2.2, it compares layer $s$ directly with the layers $t\ge\lceil3n/7\rceil$, using $J-\bigl(\tfrac{n-t}{t}\bigr)^2K$ and the positivity of $I-9K$ on nonconstant functions at rank $s$. Summing over $t$ excludes an explicit interval of values of $b_s$.

\section{The two certificates}

\subsection*{Ground sizes \texorpdfstring{$17\le n<100$}{17 <= n < 100}} Each of the 83 values of $n$ has a list of proposed lower bounds for successive layers, 2{,}788 in total. For $n\ge18$ a checker written in Lean verifies every step with exact fractions of integers. Its soundness theorem (\id{checkRow\_sound}) states that acceptance excludes a chain; the case $n=17$ is proved separately. The result is \id{no\_chain\_small}.

\subsection*{All \texorpdfstring{$n\ge100$}{n >= 100}} Put $x=t/n$ and $v=1/n$. The lower bounds are now two fixed polynomials in $(x,v)$, one for $d_t$ and one for $b_t$, with a correction $\varepsilon\in[0,\frac1{25}]$ in the second that accounts for the starting density. Checking that these barriers propagate leads mainly to two kinds of inequalities.
\begin{itemize}
\item \emph{One-variable inequalities.} The low-density case, split according to $n\bmod4$ and to the rounding in $\lceil3n/7\rceil$, reduces to the positivity of 84 polynomials in $n$ of degree at most $16$. Expanded in powers of $n-100$, they have nonnegative coefficients and a positive constant term.
\item \emph{Inequalities on boxes.} The step inequality~\eqref{eq:adj}, divided by $v/(1-v)$ or by $v$, extends continuously to $v=0$. It is verified on a subdivision of the parameter domain into the 310 boxes of Table~\ref{tab:boxes}. On each box, polynomials of degree at most $3$ in three variables, with integer coefficients at scale $10^{22}$ and a rigorous error radius, enclose all the quantities involved.
\end{itemize}
Since $v$ ranges over an interval that contains $0$, a finite computation covers every $n\ge100$. No limiting argument is applied to an actual family. The conditions at both ends of the range, the last step for $d_t$, and the spectral inequalities of degrees $2$, $3$ and $4$ in the long-range estimate are proved by further polynomial expansions.

\begin{table}[ht]
\caption{Taylor-model boxes for $n\ge100$.}\label{tab:boxes}
\centering\small
\begin{tabular}{@{}llr@{}}
\toprule
Step & Range of $x=t/n$ & Boxes\\
\midrule
sections avoiding a point & $(1-3v)/4\le x\le1/2-2v$ & 69\\
full layers, lower range & $(1-3v)/4\le x\le3/7$ & 226\\
full layers, upper range & $3/7\le x\le1/2-2v$ & 14\\
last step, both parities of $n$ & $x=(1-2v)/2$ or $(1-3v)/2$ & 1\\
\midrule
total & & 310\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Evaluation in the kernel} The box checks and the finite rows for $n\ge18$ are evaluated by the Lean kernel itself, so their cost matters; the polynomial inequalities are ordinary proofs over the reals, which the kernel checks. In \id{FastModel} a Taylor model is a record with twenty explicit coefficients. In a further version a signed integer is a pair $(p,q)$ of natural numbers standing for $p-q$, shared subexpressions are computed once, and \id{PackDAG} proves that the result equals that of the previous checker. \id{FastRows} contains the checker for the finite rows, whose soundness is proved directly. These changes add nothing to the trusted base. Approximate inverses and square roots are proposed by a truncated computation, and their errors are bounded from the residuals.

\section{Formal development and verification}

The development consists of 180 Lean files using the module system of Lean 4.36.0~\cite{Lean} and Mathlib~\cite{Mathlib} at commit \texttt{fc4f59e5}. They contain 17{,}849 lines at the pinned commit; the repository and registry descriptions give the slightly lower figure 17{,}831. The file \id{Challenge.lean} contains only the definition and the statement, with a deliberate \id{sorry}. The other 179 files contain no \id{sorry} and no \id{native\_decide}. The theorem depends only on the axioms \id{propext}, \id{Classical.choice} and \id{Quot.sound}. An explicit triangle on nine points shows that the hypotheses can be satisfied with equality.

\begin{table}[ht]
\caption{Provenance.}\label{tab:prov}
\centering\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{10.4cm}@{}}
\toprule
Repository & \url{https://github.com/RoaminS/max-diversity-lean4}\\
Commit & \texttt{a42e3bb619fb90d98d5692d05202a7b255b5ada6}\\
Palomar Registry & \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-24-000012&version=1}{\texttt{PALOMAR-2026-12-24-000012}}, version 1\\
Verification run & \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/51314948284}{\texttt{51314948284}}, 13 min 13 s for the whole workflow\\
Archive & \href{https://doi.org/10.5281/zenodo.25596215}{\texttt{doi:10.5281/zenodo.25596215}} (release v1.0.0)\\
Formal Conjectures & pull request \href{https://github.com/google-deepmind/formal-conjectures/pull/11733}{\#11733}, open as a draft on December 24, 2026\\
\bottomrule
\end{tabular}
\end{table}

The Palomar Registry~\cite{Palomar} rebuilt the project in a Bubblewrap sandbox. Its comparator confirmed that \id{Solution.lean} proves the statement of \id{Challenge.lean}, and the independent kernels \id{con-ron} and \id{nanoda} accepted the exported proof. The compared declaration lives in the namespace \id{Arxiv2612\_08871}, because the registry requires unescaped names; the definition and the statement are otherwise those of~\cite{FC}. An earlier build, made before this namespace wrapper was added, started from an empty project cache with downloaded Mathlib files and ran 18{,}611 Lake jobs in about 23 minutes; its comparator ran without a sandbox. A separate Python script in the repository repeats the arithmetic outside Lean, and the formal proof does not depend on it.

These checks certify the formal statement. The registry's editorial review was automated, with outcome ``neutral'', and the work has not been refereed by a human expert. The present text is an informal account; where it and the Lean sources differ, the sources are authoritative.

\begin{remark}
Some metadata files of the archived commit, and the registry entry derived from them, contain bibliographic errors: a wrong DOI, title and date for work of Frankl and Wang, a wrong title for~\cite{FK}, and a wrong initial for the author of~\cite{Zhang}. The bibliography below has the correct data. The proofs are not affected.
\end{remark}

\section*{Use of AI and responsibility}
The proof and the Lean development were produced with AI systems (OpenAI GPT-6.3 Astra in Codex and Google Gemini~4 Neon in Antigravity) directed by the author. This note was drafted by Anthropic's Claude Opus~5.6 from the documentation and sources of the repository. The Lean kernel certifies the formal statement, but not this exposition, its account of the literature, or the novelty of the result. The author takes responsibility for the content.

\end{document}